\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\SYT}{\operatorname{SYT}}
\newcommand{\des}{\operatorname{des}}
\newcommand{\st}{\operatorname{st}}
\newcommand{\T}{\mathcal T}
\newcommand{\sw}{\leftrightarrow}
\begin{document}
\title{Symmetries of refined descents on three-row rectangular tableaux and a conjecture of Sulanke}
\hypersetup{pdftitle={Symmetries of refined descents on three-row rectangular tableaux and a conjecture of Sulanke},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 25 December 2026}
\maketitle
\begin{abstract}
For a standard Young tableau of rectangular shape $(n,n,n)$ let $b_{r,s}$ be the number of entries $i$ in row $r$ such that $i+1$ is in row $s$. We prove that $b_{1,2}+b_{2,2}+b_{2,3}$ has the same distribution as the number of descents $b_{1,2}+b_{1,3}+b_{2,3}$. This was conjectured by Sulanke in 2005 and restated by Elizalde. We also prove Elizalde's conjecture that there are two involutions on these tableaux that permute the statistics $b_{r,s}$ in a prescribed way. The main tool is a bijection given by a short algorithm with two stacks. It follows that the joint distribution of the nine statistics, after a shift of two of them by one, is invariant under a group of order $12$. The proofs of both conjectures are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $\SYT(n^3)$ be the set of standard Young tableaux of shape $(n,n,n)$, with rows numbered from top to bottom. For $T\in\SYT(n^3)$ and $1\le r,s\le3$ let $b_{r,s}(T)$ be the number of $i$ with $1\le i\le 3n-1$ such that $i$ is in row $r$ and $i+1$ is in row $s$. The number of descents is $\des=b_{1,2}+b_{1,3}+b_{2,3}$. The number of tableaux $T\in\SYT(n^3)$ with $\des(T)-2=h$ is the \emph{$3$-Narayana number} $N(3,n,h)$ \cite{sulanke04}, \cite[(4)]{elizalde}. A statistic on $\SYT(n^3)$ has a \emph{$3$-Narayana distribution} if it has the same distribution as $\des-2$.

Sulanke~\cite{sulanke05} studied linear combinations of the $b_{r,s}$ and conjectured that several of them have a $3$-Narayana distribution. Elizalde~\cite[Conjecture~6.7]{elizalde} states that the open cases reduce to the two statistics
\[
 \st_1=b_{1,2}+b_{2,2}+b_{2,3}-2,\qquad \st_2=b_{1,1}+b_{1,3}+b_{2,3}-1,
\]
and proves the conjecture for $\st_2$ \cite[Proposition~6.8]{elizalde}. For $\st_1$ he shows that it would follow from either part of the following conjecture. We prove it.

\begin{theorem}[{\cite[Conjecture~6.9]{elizalde}}]\label{thm:main}
For every $n\ge1$ there exist involutions $\alpha,\delta\colon\SYT(n^3)\to\SYT(n^3)$ with the following properties:
\begin{itemize}
\item $\alpha$ swaps $b_{1,1}\sw b_{2,1}$, $b_{1,2}\sw b_{2,3}$, $b_{1,3}\sw b_{2,2}$, and $b_{3,2}\sw b_{3,3}$, and it preserves $b_{3,1}$;
\item $\delta$ swaps $b_{2,1}\sw b_{2,3}-1$, and it preserves $b_{1,2}$, $b_{2,2}$, and $b_{3,2}$.
\end{itemize}
\end{theorem}

Here ``$\alpha$ swaps $f\sw g$'' means that $f(\alpha(T))=g(T)$ and $g(\alpha(T))=f(T)$ for all $T$.

\begin{corollary}[{\cite[Conjecture~6.7]{elizalde}, after \cite[Conjecture~1]{sulanke05}}]\label{cor:sulanke}
The statistic $\st_1$ has a $3$-Narayana distribution on $\SYT(n^3)$.
\end{corollary}
\begin{proof}[Proof \textup{(\cite{elizalde})}]
$\des(\alpha(T))=b_{1,2}(\alpha(T))+b_{1,3}(\alpha(T))+b_{2,3}(\alpha(T))=b_{2,3}(T)+b_{2,2}(T)+b_{1,2}(T)=\st_1(T)+2$.
\end{proof}

The involution $\alpha$ comes from an explicit bijection $\mu$, defined in Section~\ref{sec:mu} by an algorithm with two stacks. In Section~\ref{sec:inv} we deduce Theorem~\ref{thm:main}. In Section~\ref{sec:group} we combine $\alpha$ with symmetries that Elizalde proved, and obtain a group of order $12$ that acts on the joint distribution of all nine statistics.

\section{Ballot words}
We identify $T\in\SYT(n^3)$ with the word $w=w_1\cdots w_{3n}$ in which $w_i$ is the row of $T$ that contains $i$. This identifies $\SYT(n^3)$ with the set $\mathcal B_n$ of \emph{ballot words}. These are the words with $n$ letters $1$, $n$ letters $2$, and $n$ letters $3$ in which every prefix has at least as many $1$s as $2$s and at least as many $2$s as $3$s. Then $b_{r,s}(w)$ is the number of positions at which the letter $r$ is immediately followed by the letter $s$, and we use this definition of $b_{r,s}$ for all words. We write $|u|_r$ for the number of letters $r$ in a word $u$.

For $n\ge1$ a word in $\mathcal B_n$ starts with $1$ and ends with $3$. The first claim is clear. For the second, remove the last letter. The remaining prefix $p$ satisfies $|p|_1\ge|p|_2\ge|p|_3$, and exactly one of these numbers is $n-1$, so it is $|p|_3$.

\section{The bijection \texorpdfstring{$\mu$}{mu}}\label{sec:mu}
\subsection{The algorithm}
A \emph{state} is a triple $(B,c,A)$, where $c$ is a word and $B$, $A$ are stacks of words. The initial state has $c=2$ and empty stacks. Read the letters of $w\in\mathcal B_n$ from left to right, and change the state as follows.
\begin{itemize}
\item Letter $1$: push the word $3c$ onto $A$, and set $c:=2$.
\item Letter $2$: push $c$ onto $B$. Then pop a word from $A$, and let $c$ be this word.
\item Letter $3$: pop a word $b$ from $B$, and set $c:=1\,b\,c$.
\end{itemize}
After a prefix $p$ of $w$ has been read, $A$ contains $|p|_1-|p|_2$ words and $B$ contains $|p|_2-|p|_3$ words. So the ballot condition says exactly that a word is available whenever one is popped, and both stacks are empty at the end. We call $B$, $c$, $A$ after the last step the \emph{final state}. We will see that its word $c$ ends with $2$, and we define $\mu(w)$ by $c=\mu(w)2$.

For example, let $w=112312233$. The states after each letter are as follows; the top of a stack is written first.
\begin{center}
\begin{tabular}{clll}
letter & $B$ & $c$ & $A$\\\hline
 & $\varnothing$ & $2$ & $\varnothing$\\
1 & $\varnothing$ & $2$ & $32$\\
1 & $\varnothing$ & $2$ & $32,\ 32$\\
2 & $2$ & $32$ & $32$\\
3 & $\varnothing$ & $1232$ & $32$\\
1 & $\varnothing$ & $2$ & $31232,\ 32$\\
2 & $2$ & $31232$ & $32$\\
2 & $31232,\ 2$ & $32$ & $\varnothing$\\
3 & $2$ & $13123232$ & $\varnothing$\\
3 & $\varnothing$ & $1213123232$ & $\varnothing$
\end{tabular}
\end{center}
So $\mu(w)=121312323$.

\subsection{The segments}
The words $c$ and the words in the stacks are called \emph{segments}. Let $\T$ be the smallest set of words such that $2\in\T$, such that $3x\in\T$ for $x\in\T$, and such that $1xy\in\T$ for $x,y\in\T$. By induction on the number of steps, all segments belong to $\T$.

\begin{lemma}\label{lem:code}
\begin{enumerate}
\item[(a)] Every $x\in\T$ ends with $2$ and satisfies $|x|_2=|x|_1+1$. Every proper prefix $p$ of $x$ satisfies $|p|_2\le|p|_1$.
\item[(b)] If $xy=x'y'$ with $x,x'\in\T$ and arbitrary words $y,y'$, then $x=x'$ and $y=y'$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) follows by induction on the construction of $x$. In the case $1xy$ a nonempty proper prefix is $1p$, where $p$ is a proper prefix of $x$, or $1xp$, where $p$ is a proper prefix of $y$; then $|1xp|_2=|x|_1+1+|p|_2\le|1xp|_1$. For (b), one of the words $x$, $x'$ is a prefix of the other. By (a) it cannot be a proper prefix.
\end{proof}

\begin{lemma}\label{lem:first}
After a letter $r$ has been read, $c$ starts with the letter $\varphi(r)$, where
\[
 \varphi(1)=2,\qquad\varphi(2)=3,\qquad\varphi(3)=1 .
\]
\end{lemma}
\begin{proof}
This is clear for $r=1$ and $r=3$. All words in $A$ start with $3$, which gives the case $r=2$.
\end{proof}

\begin{proposition}\label{prop:ballot}
If $w\in\mathcal B_n$, then $\mu(w)\in\mathcal B_n$.
\end{proposition}
\begin{proof}
For a state $(B,c,A)$ with $B=(b_1,\dots,b_m)$ and $A=(a_1,\dots,a_j)$, where $b_1$ and $a_1$ are the tops, consider the word $W=b_m\cdots b_1\,c\,a_1\cdots a_j$. The initial word is $W=2$. The letter $1$ inserts $23$ before $c$ into $W$, the letter $2$ does not change $W$, and the letter $3$ inserts $1$ before $b_1$. So at the end $W=c=\mu(w)2$ contains $n$ letters $1$, $n+1$ letters $2$, and $n$ letters $3$. These insertions preserve the property that every prefix has at least as many $2$s as $3$s. So $\mu(w)$ has this property. Since $\mu(w)2\in\T$, Lemma~\ref{lem:code}(a) shows that every prefix of $\mu(w)$ has at least as many $1$s as $2$s.
\end{proof}

\begin{proposition}\label{prop:bij}
The map $\mu\colon\mathcal B_n\to\mathcal B_n$ is a bijection.
\end{proposition}
\begin{proof}
Since $\mathcal B_n$ is finite, it suffices to show that $w$ can be recovered from the final state $(\varnothing,\mu(w)2,\varnothing)$. We undo the steps one by one. The number of steps is $3n$. By Lemma~\ref{lem:first} the first letter of $c$ tells which letter was read last. If it was $1$, then the top of $A$ is $3c'$, and $c'$ is the previous word $c$. If it was $2$, then the previous $c$ is the top of $B$, and the present $c$ goes back to the top of $A$. If it was $3$, then $c=1bc'$ with $b,c'\in\T$, and $b$ and $c'$ are determined by Lemma~\ref{lem:code}(b). In each case the previous state is determined.
\end{proof}

\subsection{Adjacent pairs}
\begin{proposition}\label{prop:pairs}
Let $n\ge1$, $w\in\mathcal B_n$, and $v=\mu(w)$. Then for $r=1,2,3$
\[
 b_{3,\varphi(r)}(v)=b_{r,1}(w),\qquad b_{1,\varphi(r)}(v)=b_{r,2}(w),\qquad b_{2,\varphi(r)}(v)=b_{r,3}(w).
\]
\end{proposition}
\begin{proof}
We count the adjacent pairs inside the segments. A pair arises when two words are concatenated, and then it is never destroyed or duplicated. The first step reads $1$ when $c=2$, and it creates the pair $32$. Consider a later step, and let $r$ be the letter that was read before it. By Lemma~\ref{lem:first}, $c$ starts with $\varphi(r)$.
\begin{itemize}
\item If the step reads $1$, it creates the pair $3\,\varphi(r)$.
\item If the step reads $2$, it creates no pair. It pushes onto $B$ a word that starts with $\varphi(r)$.
\item If the step reads $3$, it creates the pair $2\,\varphi(r)$, since $b$ ends with $2$, and the pair $1\,x$, where $x$ is the first letter of $b$.
\end{itemize}
Every word pushed onto $B$ is popped exactly once. So the pairs $1\,\varphi(r)$ correspond to the occurrences of $r2$ in $w$. Likewise the pairs $2\,\varphi(r)$ correspond to the occurrences of $r3$, and the pairs $3\,\varphi(r)$ correspond to the occurrences of $r1$, except for the additional pair $32$ from the first step. This gives the numbers of pairs in the final word $c=v2$. Since $v\in\mathcal B_n$ by Proposition~\ref{prop:ballot} and $n\ge1$, the word $v$ ends with $3$. So $v2$ has exactly one pair more than $v$, namely $32$. This cancels the additional pair.
\end{proof}

In other words, $\mu$ permutes the statistics as follows, where $b'_{r,s}=b_{r,s}(\mu(w))$ and $b_{r,s}=b_{r,s}(w)$:
\begin{equation}\label{eq:mu}
\begin{pmatrix}b'_{1,1}&b'_{1,2}&b'_{1,3}\\b'_{2,1}&b'_{2,2}&b'_{2,3}\\b'_{3,1}&b'_{3,2}&b'_{3,3}\end{pmatrix}
=\begin{pmatrix}b_{3,2}&b_{1,2}&b_{2,2}\\b_{3,3}&b_{1,3}&b_{2,3}\\b_{3,1}&b_{1,1}&b_{2,1}\end{pmatrix}.
\end{equation}

\section{The involutions}\label{sec:inv}
Let $\rho$ be the rotation of tableaux. On words, $\rho(w)$ is obtained by reversing $w$ and replacing every letter $r$ by $4-r$. This is an involution on $\mathcal B_n$, and $b_{r,s}(\rho(w))=b_{4-s,4-r}(w)$ \cite[Lemma~6.4]{elizalde}. Let $\alpha_0=\rho\circ\mu$. By~\eqref{eq:mu}, for all $w\in\mathcal B_n$,
\begin{equation}\label{eq:alpha}
\begin{gathered}
 b_{1,1}(\alpha_0(w))=b_{2,1}(w),\quad b_{1,2}(\alpha_0(w))=b_{2,3}(w),\quad b_{1,3}(\alpha_0(w))=b_{2,2}(w),\\
 b_{2,1}(\alpha_0(w))=b_{1,1}(w),\quad b_{2,2}(\alpha_0(w))=b_{1,3}(w),\quad b_{2,3}(\alpha_0(w))=b_{1,2}(w),\\
 b_{3,1}(\alpha_0(w))=b_{3,1}(w),\quad b_{3,2}(\alpha_0(w))=b_{3,3}(w),\quad b_{3,3}(\alpha_0(w))=b_{3,2}(w).
\end{gathered}
\end{equation}
So the bijection $\alpha_0$ has the properties required of $\alpha$, except that we have not shown that it is an involution. The following lemma avoids this question.

\begin{lemma}\label{lem:inv}
Let $f\colon X\to X$ be a bijection, let $s\colon X\to S$ be a map, and let $t\colon S\to S$ be an involution such that $s(f(x))=t(s(x))$ for all $x\in X$. Then there is an involution $g\colon X\to X$ with $s(g(x))=t(s(x))$ for all $x\in X$.
\end{lemma}
\begin{proof}
Choose a total order on $S$. Put $g(x)=f(x)$ if $s(x)<t(s(x))$, $g(x)=f^{-1}(x)$ if $s(x)>t(s(x))$, and $g(x)=x$ if $s(x)=t(s(x))$. Since $s(f^{-1}(x))=t(s(x))$ as well, $s(g(x))=t(s(x))$ in all cases. If $s(x)<t(s(x))$ and $y=f(x)$, then $s(y)=t(s(x))>s(x)=t(s(y))$, so $g(y)=f^{-1}(y)=x$. The case $s(x)>t(s(x))$ is similar.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The permutation of the nine statistics in~\eqref{eq:alpha} is an involution. Lemma~\ref{lem:inv}, applied to $f=\alpha_0$ and $s=(b_{r,s})_{1\le r,s\le3}$, gives $\alpha$.

For $\delta$ we use an involution of Elizalde. By \cite[Lemma~6.6(a)]{elizalde} there is an involution $\sigma_1$ of $\SYT(n^3)$ that swaps $b_{1,1}\sw b_{1,2}-1$ and preserves $b_{1,3}$, $b_{2,3}$, and $b_{3,3}$. Put $\delta=\alpha_0^{-1}\circ\sigma_1\circ\alpha_0$. This is an involution. Let $T\in\SYT(n^3)$ and $U=\alpha_0(T)$, so that $\alpha_0(\delta(T))=\sigma_1(U)$. By~\eqref{eq:alpha},
\[
 b_{2,1}(T)=b_{1,1}(U),\quad b_{2,3}(T)=b_{1,2}(U),\quad b_{1,2}(T)=b_{2,3}(U),\quad b_{2,2}(T)=b_{1,3}(U),\quad b_{3,2}(T)=b_{3,3}(U),
\]
and the same equations hold with $\delta(T)$ and $\sigma_1(U)$ in place of $T$ and $U$. So the properties of $\sigma_1$ are exactly the required properties of $\delta$.
\end{proof}

\section{The joint distribution}\label{sec:group}
We arrange the statistics in the matrix
\[
 K=\begin{pmatrix}K_{1,1}&K_{1,2}&K_{1,3}\\K_{2,1}&K_{2,2}&K_{2,3}\\K_{3,1}&K_{3,2}&K_{3,3}\end{pmatrix}
 =\begin{pmatrix}b_{1,3}&b_{1,2}-1&b_{1,1}\\b_{2,3}-1&b_{2,2}&b_{2,1}\\b_{3,3}&b_{3,2}&b_{3,1}\end{pmatrix}.
\]
So the columns of the matrix $(b_{r,s})$ are written in reverse order, and $1$ is subtracted from $b_{1,2}$ and from $b_{2,3}$. All rows and columns of $K$ have the sum $n-1$. For $\pi\in S_3$ let $K^\pi=(K_{\pi(r),\pi(s)})_{r,s}$.

\begin{corollary}\label{cor:group}
Let $n\ge1$. On $\SYT(n^3)$, the matrices $K$, $K^\pi$ for $\pi\in S_3$, and the transpose of $K$ have the same distribution. In particular, the six statistics
\[
 b_{1,1},\quad b_{1,2}-1,\quad b_{2,1},\quad b_{2,3}-1,\quad b_{3,2},\quad b_{3,3}
\]
have the same distribution, and so do the three statistics $b_{1,3}$, $b_{2,2}$, $b_{3,1}$.
\end{corollary}
\begin{proof}
By~\eqref{eq:alpha}, $K(\alpha_0(T))=K(T)^{\pi}$ with $\pi=(1\,2)$. By \cite[Lemma~6.4]{elizalde}, $b_{r,s}(\rho(T))=b_{4-s,4-r}(T)$, which means that $K(\rho(T))$ is the transpose of $K(T)$. By \cite[Lemma~6.6(f)]{elizalde} there is an involution of $\SYT(n^3)$ that swaps $b_{2,1}\sw b_{1,2}-1$, $b_{2,3}-1\sw b_{3,2}$, and $b_{1,3}\sw b_{3,1}$, and preserves $b_{1,1}$, $b_{2,2}$, and $b_{3,3}$. It replaces $K$ by the transpose of $K^{(1\,3)}$. If we apply $\rho$ after it, we get a bijection that replaces $K$ by $K^{(1\,3)}$. The transpositions $(1\,2)$ and $(1\,3)$ generate $S_3$. The group $S_3$ acts transitively on the six positions outside the diagonal and on the three diagonal positions.
\end{proof}

These are $12$ symmetries. For $3\le n\le7$ we computed the joint distribution and found that no other combination of a permutation of the rows, a permutation of the columns, and a transposition preserves the distribution of $K$.

\section{Remarks}
\textbf{Origin of $\mu$.} Kenyon, Miller, Sheffield, and Wilson~\cite{kmsw} encode plane bipolar orientations by lattice walks. For triangulations their walks have three kinds of steps, and ballot words correspond to triangulations with a fixed boundary. We found $\mu$ by reflecting the triangulation: $b_{r,s}$ counts inner edges by their roles in the two adjacent triangles, and a reflection exchanges the two triangles. The proof above does not use this. The picture suggests that $\mu$ is an involution, and this is true for $n\le6$ by computation. Then $\alpha_0$ would also be an involution, since~$\rho$ and~$\mu$ would commute; this too holds for $n\le6$. We do not need these facts, and we do not prove them.

\textbf{More rows.} For four rows and $n=2,3,4$ we tested the analogous statement, in which $1$ is subtracted from $b_{1,2}$, $b_{2,3}$, $b_{3,4}$, the columns are reversed, and the rows and columns are permuted simultaneously. It is false. We do not know whether a weaker symmetry holds.

\section{Formalization}
Theorem~\ref{thm:main} and Corollary~\ref{cor:sulanke} are formalized in Lean~4~\cite{lean} (\texttt{v4.36.0}) with Mathlib~\cite{mathlib} (tag \texttt{v4.36.0}), in \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{555766da602a959e37a7d6a40b07645279f81d0c}). The main statements, with symbols transcribed to ASCII, are:
\begin{verbatim}
theorem conjecture_6_9_alpha {n : Nat} (hn : 0 < n) :
  exists a : SYT n -> SYT n, Function.Involutive a /\ forall t,
    (a t).pairs one one = t.pairs two one /\
    (a t).pairs two one = t.pairs one one /\
    (a t).pairs one two = t.pairs two three /\
    (a t).pairs two three = t.pairs one two /\
    (a t).pairs one three = t.pairs two two /\
    (a t).pairs two two = t.pairs one three /\
    (a t).pairs three two = t.pairs three three /\
    (a t).pairs three three = t.pairs three two /\
    (a t).pairs three one = t.pairs three one

theorem conjecture_6_9_delta {n : Nat} (hn : 0 < n) :
  exists d : SYT n -> SYT n, Function.Involutive d /\ forall t,
    (d t).pairs two one + 1 = t.pairs two three /\
    (d t).pairs two three = t.pairs two one + 1 /\
    (d t).pairs one two = t.pairs one two /\
    (d t).pairs two two = t.pairs two two /\
    (d t).pairs three two = t.pairs three two

theorem conjecture_6_7_st1 {n : Nat} (hn : 0 < n) (k : Nat) :
  Nat.card {t : SYT n // t.pairs one two + t.pairs two two
                           + t.pairs two three = k} =
    Nat.card {t : SYT n // t.des = k}
\end{verbatim}
Here \texttt{SYT n} is the type of standard Young tableaux of shape $(n,n,n)$, given as bijections from the cells to $\{0,\dots,3n-1\}$ that increase along rows and down columns, and \texttt{t.pairs r s} is $b_{r,s}(t)$. That $\des-2$ has a $3$-Narayana distribution is the definition used here; its equivalence with Sulanke's definition by ascents and with his explicit formula is cited and not formalized. Corollary~\ref{cor:group} is not formalized.

The files in the directory \path{Proofs} are \path{ThreeRowDefs.lean} (ballot words), \path{ThreeRowMirror.lean} (Section~\ref{sec:mu}; the final result is \texttt{mirror\_exists}), \path{ThreeRowSigma.lean} (the involution $\sigma_1$), \path{ThreeRowMain.lean} (Section~\ref{sec:inv} for ballot words), \path{ThreeRowTableau.lean} (tableaux, the statements above, and \texttt{conjecture\_6\_7\_st2}, which is the case of $\st_2$), and \path{Check/ThreeRow.lean} (the axiom check). \texttt{\#print axioms} reports only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

The formal proof does not cite~\cite{elizalde} for $\sigma_1$ but contains a proof for ballot words. Delete the letters $1$ from $w\in\mathcal B_n$. For every remaining letter record whether it was preceded by $1$ in $w$. For $1\le i\le n-1$ record also, at the $(i+1)$-st letter $2$, whether the $i$-th letter $1$ was followed by a letter other than $1$. The word $w$ can be recovered from these data. The involution exchanges and negates the two bits at each letter $2$ except the first. (In the Lean file the first letter $2$ also carries two bits. They are always \texttt{true} and \texttt{false}, in this order, and the exchange does not change them.) A count of the bits shows that the result again comes from a ballot word, that $b_{1,1}$ and $b_{1,2}-1$ are exchanged, and that $b_{1,3}$, $b_{2,3}$, and $b_{3,3}$ do not change.

A search on 25 December 2026 (arXiv, Zenodo, GitHub, and the web) found no earlier proof of Corollary~\ref{cor:sulanke} or Theorem~\ref{thm:main}.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}